\documentclass[11pt,a4paper]{article}
\usepackage[left=27mm,right=27mm,top=22mm,bottom=25mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage[nopatch=footnote]{microtype}
\usepackage{booktabs,enumitem,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{arrowblue}{HTML}{174CA0}
\usepackage[colorlinks,allcolors=.,citecolor=arrowblue]{hyperref}
\hypersetup{
  pdftitle={Secret-Key Doubly Efficient PIR from One-Way Functions},
  pdfauthor={Valerio Cini, Jeffrey Champion, Giulio Malavolta},
  pdfsubject={Technical overview},
  pdfdisplaydoctitle=true,
  bookmarksopen=true
}

\newcommand{\F}{\mathbb F_2}
\newcommand{\eps}{\varepsilon}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\MI}{\mathsf I}
\newcommand{\DB}{\mathsf{DB}}
\newcommand{\pDB}{\widetilde{\DB}}
\newcommand{\pN}{\widetilde N}
\newcommand{\KeyGen}{\mathsf{KeyGen}}
\newcommand{\Prep}{\mathsf{Prep}}
\newcommand{\Query}{\mathsf{Query}}
\newcommand{\Resp}{\mathsf{Resp}}
\newcommand{\idx}[1]{[\![#1]\!]}
\newcommand{\Arr}{\mathcal A}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\papertitle}[2]{\href{#1}{\textcolor{arrowblue}{#2}}}

\setlist[itemize]{leftmargin=1.7em,itemsep=4pt,topsep=5pt,parsep=0pt}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 1pt}

\begin{center}
  {\LARGE Secret-Key Doubly Efficient PIR\\[2pt]from One-Way Functions\par}
  \bigskip
  {\large Valerio Cini \qquad Jeffrey Champion \qquad Giulio Malavolta\par}
  \smallskip
  {\itshape Bocconi University, Milan, Italy\par}
\end{center}

\pdfbookmark[1]{Abstract}{abstract}
\begin{abstract}
\setlength{\parskip}{3pt}
We show that one-way functions are necessary and sufficient for
single-server secret-key doubly efficient private information retrieval
(SK-DEPIR).

\begin{enumerate}[leftmargin=1.7em,itemsep=4pt,topsep=4pt,parsep=0pt]
  \item \emph{Constant rounds with a passive server.}
  We give a fully black-box construction from one-way functions,
  disproving a conjecture of Lin, Mook and Wichs \mbox{(EUROCRYPT~2025)}.
  The server is passive and simply returns the bits requested by the client.

  \item \emph{Two rounds with an active server.}
  Our second construction achieves perfect correctness and makes
  non-black-box use of the one-way function. The server is active and
  evaluates a garbled circuit supplied by the client to determine which
  locations to read.

  \item \emph{Reverse implication.}
  Even with polynomially many rounds and arbitrary polynomial-time server
  computation, SK-DEPIR implies the existence of one-way functions. This
  extends the nonadaptive result of Boyle, Ishai, Pass and Wootters (TCC~2017).
\end{enumerate}

\noindent Together, these results establish that one-way functions exist if and
only if interactive \mbox{SK-DEPIR}~exists.

\par\smallskip
\noindent\emph{Efficiency of both constructions.}
Let $\lambda$ be the security parameter and $N=\lambda^{\Theta(1)}$ the
database size in bits. For every fixed $0<\eps<1$, both protocols have
worst-case bounds of $O_\eps(N^\eps)$ per query on total communication,
server locality and each party's online running time. The passive-server
protocol uses $O_\eps(1)$ rounds. In both constructions, trusted preprocessing takes
$N^{O_\eps(1)}$ time and produces an encoding of $N^{O_\eps(1)}$ bits
that supports any polynomial number of queries. The client retains only
a database-independent $\lambda$-bit key between queries.
\end{abstract}

\vspace{1em}
\begin{quote}
  \small
  \setlength{\fboxsep}{9pt}
  \colorbox{black!6}{%
    \begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}
      \textbf{AI Use.}\enspace AI discovered all of this paper's original results and proofs.
    \end{minipage}%
  }
\end{quote}

\newpage
\section{Introduction}\label{sec:intro}

Can we construct private information retrieval from one-way functions
with sublinear online time for both parties? We consider single-server secret-key
doubly efficient private information retrieval (SK-DEPIR) in the sense of Lin,
Mook and Wichs~\cite[Definition~2.1]{LMW25}.

\head{Secret-key DEPIR.}
Let $\lambda$ be the security parameter and $\DB\in\{0,1\}^N$ the database.
A trusted party generates a key independently of $\DB$ and preprocesses the
database,
\[
  k\leftarrow\KeyGen(1^\lambda),\qquad
  \pDB\leftarrow\Prep(1^\lambda,k,\DB).
\]
The client keeps $k$ and the server receives $\pDB$. In the online protocol
$\Pi=(\Query,\Resp)$, the client runs $\Query(N,k,i)$ and the server runs
$\Resp(\pDB)$. The client should output $\DB[i]$ except with negligible
probability. Each invocation starts afresh with the same key and preprocessed
database.

\head{Security.}
A stateful semi-honest server follows the protocol and retains its entire
view. Given $\DB$, $\pDB$ and the transcripts of any polynomial number of
previous executions, it must have negligible advantage in distinguishing
a query for $i_0$ from one for $i_1$, for any two indices $i_0,i_1$.
In the plain model, we require both SK-DEPIR and one-way functions to be
secure against nonuniform probabilistic polynomial-time adversaries.

\head{Locality.}
The locality $\ell(\lambda,N)$ is the worst-case number of distinct locations
in $\pDB$ accessed by $\Resp$ during one execution of $\Pi$. The definition
requires polynomial-time algorithms and $\ell(\lambda,N)=o(N)$. The unkeyed
model of~\cite[Definition~4.1]{LMW23} requires deterministic preprocessing and
sublinear time for each online algorithm.

\subsection{Our results}\label{sec:results}

Fix a constant $0<\eps<1$ and let $N=\lambda^{\Theta(1)}$. We count each
message as one round. A \emph{passive} server only returns $\pDB[I]$ for a set
of locations $I$ chosen by the client. An \emph{active} server may compute
its reply using adaptive reads of $\pDB$. In both models, the server is semi-honest.

Lin, Mook and Wichs~\cite[Section~1.1]{LMW25} conjectured that SK-DEPIR has
no black-box construction from one-way functions (OWFs) alone. They proved
the two-round passive-server case~\cite[Corollary~5.2]{LMW25}.

We resolve their conjecture by showing that the restriction to two rounds
is essential to their lower bound.
Theorem~\ref{thm:main} refutes the general conjecture by giving a fully
black-box construction with a passive server in $O_\eps(1)$ rounds.
Theorem~\ref{thm:two-round} achieves two rounds with an active server
under the same assumption. This construction falls outside the scope of the
conjecture because it makes non-black-box use of the OWF.

\begin{theorem}[Informal]\label{thm:main}
For every constant $0<\eps<1$, there is a fully black-box construction of
passive-server SK-DEPIR from one-way functions in the sense
of~\cite[Definition~2.3]{LMW25}. For $N=\lambda^{\Theta(1)}$ it uses
$O_\eps(1)$ rounds per query with the following worst-case bounds.
\begin{itemize}
  \item Locality, total communication and each party's online time are $O_\eps(N^\eps)$.
  \item $\KeyGen$ takes $O(\lambda)$ time. The client retains a single $\lambda$-bit key.
  \item $\Prep$ takes $N^{O_\eps(1)}$ time and $\pN=|\pDB|=N^{O_\eps(1)}$.
\end{itemize}
\end{theorem}

\begin{theorem}[Informal]\label{thm:two-round}
For every constant $0<\eps<1$, there is a non-black-box construction of
two-round active-server SK-DEPIR from one-way functions. It achieves perfect
correctness and, for $N=\lambda^{\Theta(1)}$, satisfies all the worst-case
bounds in Theorem~\ref{thm:main}.
\end{theorem}

\newpage
\noindent\begin{minipage}{\linewidth}
\centering
\captionsetup{type=table,position=top,justification=centering,skip=4pt}
\caption{Worst-case bounds, with time in steps and storage, state, communication and locality in bits.}
\label{tab:efficiency}
\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lc@{\hspace{1.4em}}lcc@{}}
\toprule
\textbf{Resource} & \textbf{Both} & \textbf{Property} &
\textbf{Theorem~\ref{thm:main}} & \textbf{Theorem~\ref{thm:two-round}} \\
\cmidrule(r{.7em}){1-2}\cmidrule(l{.7em}){3-5}
Key generation time & $O(\lambda)$ & Server & Passive & Active \\
Preprocessing time, server storage & $N^{O_\eps(1)}$ &
Use of OWFs & Fully black-box & Non-black-box \\
Persistent client state $|k|$ & $\lambda$ & Rounds & $O_\eps(1)$ & $2$ \\
\begin{tabular}[c]{@{}l@{}}Online time per party,\\communication, locality\end{tabular} & $O_\eps(N^\eps)$ &
Correctness error & Negligible & $0$ \\
\bottomrule
\end{tabular*}
\end{minipage}

\par\bigskip
\noindent We extend the converse of Boyle et al.~\cite[Proposition~3.4]{BIPW17}
to interactive SK-DEPIR.

\begin{theorem}[Informal]\label{thm:converse}
The existence of SK-DEPIR implies the existence of one-way functions,
even for protocols with polynomially many rounds and arbitrary
polynomial-time server computation.
\end{theorem}

\noindent Combining Theorem~\ref{thm:converse} with either
Theorem~\ref{thm:main} or Theorem~\ref{thm:two-round} yields the following
equivalence.

\begin{corollary}[Informal]\label{cor:equiv}
One-way functions exist if and only if interactive SK-DEPIR exists in the
sense of~\cite[Definition~2.1]{LMW25}.
\end{corollary}

\par\smallskip
\noindent\begin{minipage}{\linewidth}
\captionsetup{type=figure,skip=3pt}
\centering
\begin{tikzpicture}[
  problem/.style={draw=black!85,line width=.5pt,align=center,inner xsep=4pt,
    inner ysep=3pt,minimum height=30pt,font=\small},
  edge/.style={-{Stealth[length=5.1pt,width=4.5pt]},draw=arrowblue,line width=.9pt},
  lab/.style={font=\footnotesize,text=arrowblue,inner sep=2pt}]
  \node[problem,minimum width=82pt] (owf) {One-way\\functions};
  \node[problem,minimum width=94pt,right=103pt of owf] (prf)
    {Pseudorandom\\functions};
  \node[problem,minimum width=88pt,right=55pt of prf] (pir)
    {Interactive\\SK-DEPIR};
  \draw[edge] (owf) -- node[lab,above] {\cite{HILL99,GGM86}} (prf);
  \draw[edge] (prf) -- node[lab,above] {\S\S\,\ref{sec:passive}--\ref{sec:active}} (pir);
  \draw[edge] (pir.south) -- ++(0,-12pt)
    -| node[pos=.25,lab,fill=white] {Theorem~\ref{thm:converse}} (owf.south);
\end{tikzpicture}
\caption{Each arrow $X\to Y$ means that the existence of $X$ implies the
existence of $Y$.}
\label{fig:implications}
\end{minipage}\par

\section{Technical overview}\label{sec:overview}

Both protocols split the requested bit into two summands. A test on the
first determines which polynomial the server can safely access for the
second. The client chooses this polynomial in Theorem~\ref{thm:main} and
the server in Theorem~\ref{thm:two-round}. The converse in
Theorem~\ref{thm:converse} applies regardless of who chooses the reads.

\subsection{Constant rounds with a passive server}\label{sec:passive}

We first construct \emph{passive-server SRF-DEPIR}~\cite[Definitions~4.1 and~4.2]{LMW25}.
Only $\KeyGen$, $\Prep$ and $\Query$ have oracle access to a secret random
function $R$. We prove statistical privacy against an unbounded server.
On each request $I\subseteq\idx{\pN}$, $\Resp$ returns $\pDB[I]$.
Here $\idx m=\{0,\ldots,m-1\}$ and $[m]=\{1,\ldots,m\}$.

\newpage
\head{Offline preprocessing.}
$\Prep$ pads $\DB$ with zeros to length $2^n$, where $n=\Theta(\log N)$,
and views it as the truth table of a multilinear polynomial $g$ over $\F$.
Thus $\DB[i]=g(x)$ for the $n$-bit representation $x$ of $i$.
Before any query, $\Prep$ builds a tree rooted at $g$. Each node holds
a polynomial in $n$ variables with a public degree bound $d$, initially $n$.
Fix two degree drops $1\le t\le r$. At a leaf ($d\le 4r$), $\Prep$ stores
all coefficients through degree $d$ in a fixed order, including zeros.

\head{Preprocessing an internal node.}
For the current polynomial $g$, $\Prep$ constructs a common function $F$
and one residual polynomial $g_\Delta$ per shift $\Delta$ such that for every $x$,
\begin{equation}\label{eq:shift}
  g(x)=F(Y)+g_\Delta(x),\qquad Y=\Phi_x(\Delta),\qquad \deg g_\Delta\le d-t.
\end{equation}
The map $\Phi_x$ is a bijection for each $x$. To let the client recover
$F(Y)$ privately, $\Prep$ also constructs a function $W$ and a family of
vector-valued \emph{correction polynomials} $P_{T,y,\xi}$ of degree at
most $d-r$. At node $p$ it initializes a \emph{verification array} $\Arr_p$ to zero
and sets the bit at $R(p,Y,Z,W(Y,Z))$ to one for every pair $(Y,Z)$.
It recursively preprocesses both families in Figure~\ref{fig:preprocessing}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  part/.style={draw=black!80,line width=.5pt,align=center,inner xsep=4pt,
    inner ysep=5pt,font=\small},
  branch/.style={-{Stealth[length=5pt,width=4pt]},draw=arrowblue,line width=.85pt},
  guide/.style={draw=arrowblue,line width=.85pt}]
  \node[part,minimum width=202pt] (root) at (0,0)
    {\textbf{Internal node $p$} \quad $d>4r$\\[2pt]
     Verification array $\Arr_p$ \quad \textcolor{arrowblue}{\S\,\ref{sec:bit}}};
  \node[part,text width=188pt] (residual) at (-106pt,-68pt)
    {\textbf{Residual polynomials} \quad \textcolor{arrowblue}{\S\,\ref{sec:degree}}\\[3pt]
     One child $g_\Delta$ per shift $\Delta$\\
     Degree bound $d-t$};
  \node[part,text width=188pt] (correction) at (106pt,-68pt)
    {\textbf{Correction polynomials} \quad \textcolor{arrowblue}{\S\,\ref{sec:parallel}}\\[3pt]
     One child per coordinate of $P_{T,y,\xi}$\\
     Degree bound $d-r$};
  \draw[guide] (root.south) -- ++(0,-11pt) coordinate (fork);
  \draw[branch] (fork) -| (residual.north);
  \draw[branch] (fork) -| (correction.north);
\end{tikzpicture}
\caption{At each internal node, $\Prep$ builds every child shown, even
for zero polynomials. The public degree bounds determine where recursion stops.}
\label{fig:preprocessing}
\end{figure}

\head{What the server stores.}
$\pDB$ contains the public generator matrix of Section~\ref{sec:degree},
all arrays and all leaf lists in a fixed order. The two child families have
disjoint labels. The path $p$ prefixes every input to $R$ at that node.
$\Prep$ discards $F$ and $W$ after building the subtree.

\head{Online retrieval.}
Starting at the root with target $x$, the client runs $n^2$ parallel trials
at each internal node. In each trial it samples a uniform private point $Y$
and a uniform public challenge $\gamma$, computes a short string $Z$ from
them and queries correction polynomials to obtain
\begin{equation}\label{eq:challenge}
  B=\gamma F(Y)+W(Y,Z).
\end{equation}
The client tests a guess $a$ by reading $\Arr_p[R(p,Y,Z,B+a\gamma)]$.
The first zero certifies $F(Y)=1-a$. It then computes $\Delta=\Phi_x^{-1}(Y)$,
recursively queries $g_\Delta$ at $x$ and adds the bits as in~\eqref{eq:shift}.
At a leaf it reads the coefficients and evaluates locally.

\newpage
\subsubsection{Constructing the residual polynomials}\label{sec:degree}\label{sec:shift}

\head{Offline construction.}
Given the polynomial $g$ at an internal node and its degree bound $d$,
the preprocessor constructs $F$ and every residual polynomial $g_\Delta$
in~\eqref{eq:shift}. Here $x$ is a formal variable. For $v=x+s$, adding $g(v)$
to $g(v+s)$ cancels the leading terms. To guarantee a drop of $t$ degrees,
$\Prep$ encodes $s$ and cancels an entire interval of degrees.

\head{Encoding the shift.}
Fix a sufficiently large integer $b$, $t=\lfloor n/b^3\rfloor$ and
$r=\lfloor n/(4\sqrt b)\rfloor$. Once for the entire tree, $\Prep$ builds
an $\F$-linear code $C:\F^n\to(\F^b)^n$ of symbol distance greater than
$n-3n/b$. It chooses generators greedily outside the balls of radius
$\lfloor n-3n/b\rfloor$ around the current span. Counting centers,
supports and symbols excludes at most $2^n\cdot 2^n\cdot(2^b)^{n-3n/b}
=2^{bn-n}<2^{bn}$ words at each step.

Write $v[i]$ for bit $i$ and $c_i(s)$ for the indicator vector of
$C(s)_i$ with the zero coordinate omitted. For $\Delta=(s,\beta)$, set
\[
  D_s(v)_i=v[i]c_i(s),\qquad h=D_s(v)+\beta,\qquad
  \Phi_x(\Delta)=(v,h).
\]
For a drop $\rho$ ($t$ here, $r$ in Section~\ref{sec:parallel}), $\Prep$
seeks one $F$ such that for every fixed $s,\beta$,
\[
  \deg_v\bigl(g(v+s)+F(v,D_s(v)+\beta)\bigr)\le d-\rho.
\]
With $\rho=t$, substituting $v=x+s$ gives
$g_\Delta(x)=g(x)+F(\Phi_x(\Delta))$. For each $(s,\beta)$,
$\Prep$ recurses on $g_\Delta$ with bound $d-t$.

\head{Cancellation on a decoding ball.}
Consider a term $v_Ss_J$ of $g(v+s)$ with $|S|>d-\rho$,
where $v_S=\prod_{i\in S}v[i]$ and similarly for $s_J$. For large $n$,
$r>3n/b$. Since $d>4r$, restricting the code to $S$ gives
\[
  \operatorname{dist}(C_S)>|S|-3n/b>2r\ge 2\rho .
\]
Thus $C_S$ corrects $\rho$ symbol errors.
Let $f$ equal $s_J$ on the radius-$\rho$ ball around each $C_S(s)$, and interpolate its values as below.

Use $h_i$ as the weights on nonzero symbols and give zero the weight $v[i]+\sum_{z\ne0}h_i[z]$.
The resulting vector is $p_i=v[i]\delta_{C(s)_i}+\widetilde\beta_i$ with $\sum_z\widetilde\beta_i(z)=0$.
Adapting the cancellation argument in the proof of~\cite[Lemma~6.1, Eq.~(12)]{Rag26}, $\Prep$ adds to $F$ the polynomial
\begin{equation}\label{eq:sum}
  \sum_{w} f(w)\prod_{i\in S}p_i(w_i),
\end{equation}
where $w$ ranges over words on $S$.
In the expansion, taking no perturbations gives $v_Ss_J$.
Taking one to $\rho$ perturbations keeps every word in the decoding ball, so $f$ is constant and summing over any perturbed position gives zero.
All other terms lose at least $\rho+1$ factors of $v$.
Summing~\eqref{eq:sum} over the high-degree terms proves the desired cancellation.

\head{Why interpolation matters.}
In linear coordinates a received word has the form $(s+u_e,z_e)$, where the syndrome $z_e$ identifies the error $e$.
To recover $s_J$ we need only $z_e$ and the $|J|$ coordinates of $s+u_e$ in $J$.
If $M_\rho$ bounds the number of errors, there are at most $2^{|J|}M_\rho$ inputs.
Any Boolean function on $M$ points has an interpolant of degree at most $\lfloor\log_2 M\rfloor$~\cite{Gur97,MR16}.
Split on a varying bit, interpolate on the larger side, then multiply the correction on the smaller side by that bit or its complement.
Induction gives the bound.
Composing with the linear projection gives $\deg f\le |J|+\log_2 M_\rho$.
In~\eqref{eq:sum}, each position $i$ unused by a monomial of $f$ sums to $v[i]$.
Thus each monomial of $F$ uses at most $\deg f$ mask positions for this term.

\head{Online use.}
Once the client has learned $F(Y)$ for $Y=(v,h)$, it uses the public code
to invert $\Phi_x$. It computes $s=x+v$ and
$\beta=h+D_s(v)$ and queries the residual polynomial indexed by
$\Delta=(s,\beta)$. For a uniform $Y$, this shift is uniform for every $x$.
The server sees which polynomial the client queries, so the client must
keep the selected point $Y$ private.

\newpage
\subsubsection{Evaluating the correction polynomials in parallel}\label{sec:parallel}

The client needs $B$ in~\eqref{eq:challenge} for a fresh public challenge
$\gamma=(\gamma_1,\ldots,\gamma_L)$ with $n$ bits per block. We choose
$L$ so that $Ln=\omega(\log N)$ and repeats are negligible over
polynomially many executions. Preparing a separate polynomial for every $\gamma$ would
require superpolynomial space.

\head{Offline construction of the correction polynomials.}
The preprocessor expands $F$ as
\[
  F(v,h)=\sum_T h_T F_T(v),\qquad h_T=\prod_{(i,z)\in T}h_i[z].
\]
Each term $v_Ss_J$ canceled in Section~\ref{sec:degree} has $|J|\le t$ since $|S|>d-t$ and $|S|+|J|\le d$. By~\eqref{eq:sum}
and interpolation, each $T$ uses at most one label per position and at
most $t+\lfloor\log_2 M_t\rfloor$ positions. $\Prep$ includes all such
$T$, even when $F_T=0$.

For each $T$ and block $y\in\F^n$, $\Prep$ applies the cancellation
argument of Section~\ref{sec:degree} to each coordinate of $yF_T(v)$
with drop $r$. For every fixed offset $\xi$ this gives
\begin{equation}\label{eq:second}
  yF_T(v)=U_T(v,D_y(v)+\xi)+P_{T,y,\xi}(v),\qquad \deg_v P_{T,y,\xi}\le d-r.
\end{equation}
The same $U_T$ works for all $y$. For each label $(T,y,\xi,c)$, $\Prep$
recursively preprocesses coordinate $c$ of $P_{T,y,\xi}$ with bound
$d-r$. Here $y$ ranges over $\F^n$, $\xi$ over all $n(2^b-1)$-bit offsets,
and $c$ over $[n]$. These polynomials can serve any block in any trial.

\head{Offline construction of $W$.}
Before the client chooses $\gamma$, $\Prep$ must compute $W(Y,Z)$
for every pair $(Y,Z)$. The $L$ masks $D_{\gamma_j}(v)$ take
$Ln(2^b-1)$ bits, too many for a table index. We shorten the index
using the subset sums of Maddah-Ali and Niesen~\cite[Section~V]{MAN14}. Let
$n_0=\lceil\log_2 N\rceil$, $u=\lfloor(\log_2 n_0)/b\rfloor$ and $L=bu$.
Round $n_0$ up to a multiple $n$ of $\binom{L}{u}$. Since
$\binom{L}{u}\le 2^L\le n_0$, we still have $n=\Theta(\log N)$.

Label positions by copies of the $u$-subsets of $[L]$. Within each copy,
identify each position $i$ with its label. Allocate a cell $Z_A$ of
$2^b-1$ bits for each $(u+1)$-subset $A$. There are fewer than $bn$ cells
since $\binom{L}{u+1}/\binom{L}{u}=(L-u)/(u+1)<b$, so $Z$ has $O_b(n)$ bits.
Let $I_j$ be the positions containing $j$. For any $Z$, define $(\pi_j Z)_i$
as $Z_{i\cup\{j\}}$ for $i\notin I_j$ and zero otherwise. For $Y=(v,h)$,
$\Prep$ forms $W$ by concatenating the blocks
$W_j(Y,Z)=\sum_T h_T U_T(v,\pi_j Z)$.

\head{Online evaluation by the client.}
In each trial the client uses its $Y$ and $\gamma$ to compute
\[
  Z_A=\sum_{j\in A}v[A\setminus\{j\}]\,c_{A\setminus\{j\}}(\gamma_j).
\]
Outside $I_j$, adding $D_{\gamma_j}(v)$ to $\pi_j Z$ cancels the summand
for $j$. Every remaining term comes from a position containing $j$.
Inside $I_j$ the sum is $v[i]c_i(\gamma_j)$. Thus
\[
  \pi_j Z=D_{\gamma_j}(v)+\xi_j(\gamma,v|_{I_j}),\qquad |I_j|=nu/L=n/b.
\]
Substitute $y=\gamma_j$ and $\xi=\xi_j(\gamma,v|_{I_j})$ in~\eqref{eq:second},
multiply by $h_T$ and sum over $T$ to obtain
\[
  B_j=\gamma_j F(Y)+W_j(Y,Z)
     =\sum_T h_T P_{T,\gamma_j,\xi_j(\gamma,v|_{I_j})}(v).
\]
For every $j,T$, the client recursively queries all coordinates of
$P_{T,\gamma_j,\xi_j(\gamma,z)}$ at $v$ for \emph{all} $2^{n/b}$
assignments $z$ to $I_j$ in parallel. The list depends only on $\gamma$,
and each offset is fixed as required in~\eqref{eq:second}. The client
selects $z=v|_{I_j}$ locally and computes $B_j$ from the right-hand sum.
It never evaluates $F$ or $W$ directly.

\head{Example.}
For three blocks and three positions, write $a_{i,j}=v[i]c_i(\gamma_j)$.
The client forms
\[
  Z_{12}=a_{2,1}+a_{1,2},\qquad
  Z_{13}=a_{3,1}+a_{1,3},\qquad
  Z_{23}=a_{3,2}+a_{2,3}.
\]
For block $1$, the difference between $(0,Z_{12},Z_{13})$ and
$(a_{1,1},a_{2,1},a_{3,1})$ is $(a_{1,1},a_{1,2},a_{1,3})$.
Given $\gamma$, this depends only on $v[1]$. The client requests both
corrections and selects the right one locally.

\newpage
\subsubsection{The verification array and the query protocol}\label{sec:bit}

The correction polynomials give the client $B=\gamma F(Y)+W(Y,Z)$.
To use~\eqref{eq:shift}, it still needs $F(Y)$. The verification array
lets the client rule out a wrong guess without sending $Y$ to the server.

\head{Offline preprocessing.}
Write $m$ for the bit length of $(Y,Z)$. At node $p$, $\Prep$ initializes
$\Arr_p$ to $2^{m+1}$ zeros. For each of the $2^m$ pairs $(Y,Z)$ it sets
\[
  \Arr_p\big[R(p,Y,Z,W(Y,Z))\big]=1.
\]
Here $R$ supplies $m+1$ address bits. At least half the array remains
zero, even if some addresses coincide. Since $m=O_b(n)$, $\Prep$ can
enumerate all pairs in polynomial time, even though the number of challenges is superpolynomial.

\head{Online retrieval.}
The client runs $\Query$ and the server runs $\Resp$. The client downloads
the generator matrix once and starts at the root with target $x$.
At a leaf it reads the coefficient list and evaluates the polynomial
locally. At an internal node the client performs three steps. Throughout,
the server simply returns the bits at the requested locations.
\begin{enumerate}[leftmargin=1.7em,itemsep=4pt,topsep=5pt,parsep=0pt]
  \item \emph{Evaluate the correction polynomials.} Run $n^2$ independent trials. In each,
  sample a uniform point $Y=(v,h)$, a uniform challenge $\gamma$ and a
  fair guess $a$ for $F(Y)$. Compute $Z$ and obtain $B$ as in
  Section~\ref{sec:parallel}. Run the calls for all trials in parallel,
  using fresh coins even for repeated evaluations of the same polynomial.

  \item \emph{Read the verification array.} For all trials in parallel, request
  $\Arr_p[R(p,Y,Z,B+a\gamma)]$. The last argument of $R$ is
  \[
    B+a\gamma =
    \begin{cases}
      W(Y,Z)        & \text{if } a=F(Y),\\
      W(Y,Z)+\gamma & \text{if } a\ne F(Y).
    \end{cases}
  \]
  A correct guess always gives a one. A wrong guess at a fresh input gives
  a uniform address. Thus \emph{a zero certifies that $F(Y)=1-a$}.

  \item \emph{Evaluate one residual polynomial.} Take the first trial that returned
  zero, compute $\Delta=\Phi_x^{-1}(Y)$ and recursively query $g_\Delta$
  at $x$. Return $1-a+g_\Delta(x)$. If no trial returned zero, stop the
  entire retrieval and output a default bit.
\end{enumerate}

The order matters. Once the server sees $\Delta$, learning $Y$ could
reveal $x$. Following Bitansky, Couteau and Mazor~\cite{BCM26}, we let the
client choose the point \emph{after} reading the array replies.

\subsubsection{Security and correctness}\label{sec:security}

We first prove statistical security in the secret random function model.
Fix the values of
$R$ used by $\Prep$, and use the same public challenge strings $\gamma$ in
both experiments. Condition on all these strings being nonzero and distinct.
They may be sampled in advance for every potential trial. A wrong guess uses
the last argument $W(Y,Z)+\gamma$. At the same node and pair $(Y,Z)$ it
could match an input of $\Prep$ only if $\gamma=0$, or another wrong guess
only if the two challenges coincided. Thus every wrong guess uses a fresh
input to $R$.

\head{Coupling the executions.}
We induct on the remaining depth. At any node and for any two targets
$x,x'$, we couple the executions so that all requests, replies and failures
agree. This holds jointly over polynomially many invocations, including
repeated calls at the same node. At a leaf the client always requests the
same coefficient list.

In each trial, flip a common fair coin to decide whether both guesses are
correct. For correct guesses, use the same uniform $Y$ on both sides. The
address exposes a value of $R$ fixed in preprocessing, but the reply is one,
so this trial is never selected. For wrong guesses, draw a common uniform
shift $\Delta$ and take $Y=\Phi_x(\Delta)$ and $Y'=\Phi_{x'}(\Delta)$. Couple the two
fresh addresses identically. Under either coin outcome, each point is
uniform. Thus each client has the prescribed distribution of a uniform
point and an independent fair guess.

The parallel calls have the same polynomial identifiers, but their targets
$v$ and $v'$ may differ. The induction hypothesis applies to these targets,
including repeated calls to the same stored polynomial with fresh client
coins. If the calls complete, both clients see the same array replies. Only a
wrong guess can give a zero. The first zero therefore selects the same $\Delta$,
and induction applies again to $g_\Delta$. If all trials at a node return one, we
call this event exhaustion. Both clients then stop the entire retrieval.
Fresh inputs for wrong guesses allow this coupling to continue across
invocations.

Give the stateful adversary the same coins on both sides. In the game
of~\cite[Definition~2.1]{LMW25} the index sequence and challenge pair are
fixed. Equal views give the same decision about when to challenge. The
views thus agree unless a public challenge string is zero or repeated.

\head{Correctness.}
At a leaf the client evaluates the polynomial exactly. If the recursive
calls succeed, a zero certifies $F(Y)=1-a$ and~\eqref{eq:shift} gives the
correct bit. The only possible error is exhaustion of all $n^2$ trials at
some node, in which case the client ends the entire query with a default bit.

For distinct nonzero challenges, each trial succeeds with probability at
least $1/4$. The guess is wrong with probability $1/2$, and a fresh address
reads zero with probability at least $1/2$. We can sample these coins and
fresh addresses before the recursive calls. If $P$ bounds the number of
potential trials over all executions, the probability of a zero or repeated
challenge or any exhaustion is at most
\[
  (P+P^2)2^{-Ln}+P(3/4)^{n^2}.
\]
This is negligible since $P$ is polynomial, $n=\Theta(\log\lambda)$ and
$L$ tends to infinity.

\head{From SRF-DEPIR to SK-DEPIR.}
Following~\cite[Section~4.3]{LMW25}, we replace $R$ by a pseudorandom
function (PRF) built from one-way functions~\cite{HILL99,GGM86}.
We use a PRF with $\kappa$-bit keys, inputs and outputs. Fix $c\ge 1$
such that one PRF evaluation takes $O(\kappa^c)$ time. In the oracle
model, each call to the one-way function costs one step. For a concrete
implementation, we choose $c$ using a polynomial upper bound on the
time to evaluate the one-way function.

Choose an integer $D\ge 2c/\eps$. The algorithm $\KeyGen(1^\lambda)$
samples $k$ uniformly from $\{0,1\}^\lambda$. For a database of length $N$,
both $\Prep$ and $\Query$ use the same PRF key
\[
  \kappa=\min\{\lambda,\lfloor N^{1/D}\rfloor\},\qquad
  k'=(k_1,\ldots,k_\kappa).
\]
The choice of $D$ ensures $\kappa^c\le N^{c/D}\le N^{\eps/2}$.
The prefix $k'$ is uniform. Both algorithms read at most $\lfloor N^{1/D}\rfloor$
bits of $k$, stopping at the end of the key. With separate input tapes,
$\Prep$ can ignore $1^\lambda$. Key generation is independent of $N$.

Fix an integer $H\ge 1$ such that $N\le\lambda^H$ and $\lambda\le N^H$.
Either $\lambda=\kappa$ or $N<(\kappa+1)^D$, so
$\max\{\lambda,N\}\le(\kappa+1)^{DH}$.
Each input to $R$ has $O_b(n+Ln)$ bits and each address has
$m+1=O_b(n)$ bits. Both lengths are therefore at most $\kappa$ for
all sufficiently large $N$. We pad inputs injectively to $\kappa$ bits
and take the first $m+1$ output bits. For a random function this gives
exactly the required joint distribution of addresses.

\head{Security at the shorter key length.}
A reduction simulates $\Prep$ and every invocation of $\Query$ with
one oracle. For privacy it tests whether the server guesses the challenge
bit correctly. For correctness it tests for exhaustion. The preceding
analysis applies when the oracle is random. The simulation, including all
preprocessing calls, takes polynomial time in $\kappa$ with black-box
access to the server. Any inverse-polynomial gap in $\lambda$ would
remain inverse polynomial in $\kappa$, contradicting PRF security.%
\footnote{Several pairs $(\lambda,N)$ may give the same $\kappa$.
The bound $(\kappa+1)^{DH}$ lets us enumerate all such pairs satisfying the
size bounds in polynomial time. A nonuniform reduction can fix a pair
with largest absolute gap. For a uniform reduction, sample a pair from
the list, padding to a power of two with dummy tests.
Run the test independently with the challenge oracle, a fresh PRF and
a lazily sampled random function, obtaining bits $U,U_1,U_0$, respectively.
Accept with probability $(1+U(U_1-U_0))/2$. For a pair with signed gap
$\delta$, independence and $\mathbb E[U_1-U_0]=\delta$ give a gap of
$\delta^2/2$. Thus the gaps cannot cancel when averaged over the list.}

\newpage
\subsubsection{Efficiency}\label{sec:efficiency}

A small $t$ limits the number of mask monomials. A large $r$ limits how
often a path can branch into parallel evaluations.

\head{Counting the mask monomials.}
In Section~\ref{sec:parallel}, a label $T$ uses at most
$t+\lfloor\log_2 M_t\rfloor$ positions. To count both errors and labels, put
\[
  M_a=\sum_{i=0}^a\binom ni 2^{bi}
  \le 2^{2ba}(1+2^{-b})^n .
\]
The inequality follows by expanding the right side.
Hence $t+\lfloor\log_2 M_t\rfloor=O(n/b^2)$ and the number of possible $T$ is at most $M_{t+\lfloor\log_2M_t\rfloor}=2^{O(n/b)}$.

\head{Offline cost.}
Each node stores $2^{O_b(n)}$ bits and has at most $2^{O_b(n)}$ children.
The depth is $O_b(1)$, so $\pN=2^{O_b(n)}$. Code search, interpolation
and tabulation of $W$ block by block take $2^{O_b(n)}$ time in total.
Each internal node requires one PRF call per pair $(Y,Z)$.
Since $\kappa^c\le N^{c/D}\le N^{\eps/2}$, the total time for $\Prep$ is
$2^{O_b(n)}(1+\kappa^c)=N^{O_\eps(1)}$ for the choice of $b$ below.

\head{Online cost.}
At each internal node, evaluating the correction polynomials takes at most
\[
  n^2\cdot L\cdot n\cdot 2^{n/b}\cdot 2^{O(n/b)}
    = 2^{O(n/b)}\poly_b(n)
\]
calls, counting trials, blocks, output bits, assignments to $I_j$ and labels
$T$. Every path has at most $n/t=O_b(1)$ edges, of which at most
$n/r=O(\sqrt b)$ lead to correction polynomials. The other edges lead to
residual polynomials. Counting the $O_b(1)$ possible patterns of edge types gives at most
$2^{O(n/\sqrt b)}\poly_b(n)$ calls in total. The client draws fresh
coins only for the invocations it makes.

\head{Local work and addressing.}
At a leaf the client reads at most
$\sum_{i\le 4r}\binom ni\le 2^{O(n\log b/\sqrt b)}$ coefficients.
It generates the monomial supports directly. At internal nodes it likewise
enumerates $T$ by choosing the occupied positions and their nonzero
labels. The public $bn^2$-bit generator matrix suffices to compute $Z$,
the offsets and the inverse shift. To compute $\xi_j(\gamma,z)$, extend
$z$ by zeros outside $I_j$ to obtain $v'$ and evaluate
$\pi_j Z(v',\gamma)+D_{\gamma_j}(v')$. Each of these operations costs
$\poly_b(n)$ per item.

We encode $T$ in $bn$ bits, using zero at each unoccupied position.
Thus every edge label fits in $O_b(n)$ bits. Fixed-width path fields
padded to the maximum depth give direct addresses of $O_b(n)$ bits.
The client can sort each batch and merge duplicate addresses in
$\poly_b(n)$ time per request. The server reads and returns
one bit per requested location.

\head{Total online time.}
First count each call to $R$ at unit cost. Combining the number of
invocations with the maximum leaf size bounds communication, locality,
both parties' running times and the number of calls to $R$ by
\[
  B_b(N)=2^{O(n\log b/\sqrt b)}\poly_b(n).
\]
Here each internal invocation makes at most $n^2$ verification lookups.
Since $n\le 2\lceil\log_2 N\rceil$ and $(\log b)/\sqrt b\to0$, we can
fix $b$ large enough that $B_b(N)=O_\eps(N^{\eps/2})$, including the
polynomial factor in $n$. Reading the key prefix costs $O(\kappa)$.
Using $\kappa^c\le N^{\eps/2}$ again gives the worst-case client time
\[
  T_{\Query}=O\bigl(\kappa+B_b(N)(1+\kappa^c)\bigr)=O_\eps(N^\eps).
\]

\head{Online rounds.}
At each internal node, the client evaluates the correction polynomials
in parallel, reads the verification array in two rounds, then
evaluates at most one residual polynomial. The number of rounds $R_j$
at remaining depth $j$ satisfies $R_j\le 2R_{j-1}+2$ with $R_0=2$.
Including the two rounds for the initial matrix download gives
$O_\eps(1)$ rounds in total.
For sizes below the threshold, including when a PRF input or output
would be too short, the client downloads the database.

\newpage
\subsection{Two rounds with an active server}\label{sec:active}

In Section~\ref{sec:passive}, the client waits for a zero before revealing
$\Delta$. For a correct guess, the verification address may reveal information
about $Y$, and the first $n$ bits of $Y$ and $\Delta$ together give $x=v+s$.

In Theorem~\ref{thm:two-round}, the client sends a garbled circuit that
lets the server unmask $\Delta$ when the test certifies a wrong guess.
To finish in two rounds we also eliminate the recursive calls before and
after the test.

\head{Replacing the two families of recursive calls.}
Let $n=\lceil\log_2 N\rceil$ and let $g$ be the padded database as before.
We use variants of~\eqref{eq:shift} and~\eqref{eq:challenge}, constructed
in Sections~\ref{sec:short-residual} and~\ref{sec:public-sketch}.

\begin{enumerate}[leftmargin=1.7em,itemsep=5pt,topsep=5pt,parsep=0pt]
  \item \emph{One short list per shift.}
  For any fixed $\zeta>0$, $\Prep$ produces a bit array $F$ on $w$-bit
  points and a polynomial $P_\Delta$ for every $w$-bit shift $\Delta$.
  Here $n\le w\le C_\zeta n$. For each $x$ a public permutation $\Phi_x$ satisfies
  \begin{equation}\label{eq:short-residual}
    g(x)=F(Y)+P_\Delta(v),\qquad Y=\Phi_x(\Delta),\qquad v=Y_{1:n}.
  \end{equation}
  The client can invert $\Phi_x$ in $\poly_\zeta(n)$ time. Once the server
  learns $\Delta$, it can return the entire coefficient list of $P_\Delta$
  in $O_\zeta(N^\zeta)$ bits. The client evaluates it locally at $v$.

  \item \emph{One set of public reads for all points.}
  Put $M=2^w$. For any fixed $\delta>0$, $\Prep$ encodes $F$ in an array $A$.
  A public challenge $\gamma$ of length $\nu=\Theta_\delta(w\log w)$
  specifies locations $I_\gamma$ in $A$. From $A[I_\gamma]$ a circuit can
  evaluate, at any private input $Y$,
  \begin{equation}\label{eq:public-sketch}
    B_\gamma(Y)=\gamma F(Y)+W(Y,H_\gamma(Y)).
  \end{equation}
  Listing the reads, building the circuit and running it each take
  $M^\delta\poly_\delta(w)$ time. The public map $H_\gamma$ outputs only
  $a_H=O_\delta(w)$ bits. Thus $\Prep$ can tabulate $W$ for all $(Y,h)$
  without enumerating the challenges.
\end{enumerate}

\head{When can the server learn the shift?}
For each $Y$, the preprocessor enumerates the list
\[
  U_Y=\{W(Y,h):h\in\{0,1\}^{a_H}\}.
\]
For a fair guess $a$ of $F(Y)$, the circuit computes
\[
  u=B_\gamma(Y)+a\gamma
    =W(Y,H_\gamma(Y))+(F(Y)+a)\gamma.
\]
A correct guess gives $u\in U_Y$. A wrong guess gives $u\in U_Y+\gamma$.
Thus $u\notin U_Y$ certifies $F(Y)=1-a$. Sending $(Y,u)$ to the server
for this test would reveal $x$ as soon as the server learns $\Delta$.

For each trial, $\Prep$ registers a pseudorandom token for every pair
$(Y,u)$ with $u\in U_Y$. The circuit outputs the token for its pair and
a masked shift. On a \emph{hit}, the token appears in the dictionary.
The server may recognize $Y$ but lacks the key for the shift. On a
\emph{miss}, the server can unmask $\Delta$. A token collision can turn
a miss into a hit, so only a miss certifies a wrong guess.

\head{What if every token hits?}
The circuit also masks $x$ with the sum of $n^2$ pads, one per parallel
trial. Each hit lets the server remove the corresponding pad. If all
tokens hit, the server reads the requested bit directly. This guarantees
perfect correctness. Section~\ref{sec:active-privacy} shows that the
probability of this disclosure is negligible.

\begin{table}[!ht]
\centering
\caption{How the server chooses its final read. In the final hybrid of
Section~\ref{sec:active-privacy}, outside the exceptional events bounded there,
the shifts for all misses are jointly uniform given the tokens and the hit pattern.}
\label{tab:token-test}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Test outcome} & \textbf{What the server may learn} & \textbf{Action}\\
\midrule
Hit in trial $r$ & The point $Y_r$ & Keep a key for the fallback\\
One or more misses & All shifts $\Delta_r$ for misses & Return the list for the first miss\\
Hits in all trials & The requested index $x$ & Return $g(x)$ directly\\
\bottomrule
\end{tabular*}
\end{table}

\newpage
\subsubsection{The two rounds}\label{sec:active-protocol}

Let $q=n^2$ be both the number of trials and the token length. For an
internal security parameter $\kappa$ chosen in Section~\ref{sec:active-efficiency},
split the first $4\kappa$ bits of a uniform $\lambda$-bit key into independent
keys $K_L,K_{\mathrm{tok}},K_-,K_+$. Write $G$ for a PRF with separate domains
for each use. All seeds have $\kappa$ bits.

\head{Preprocessing.}
Store the database, the lists for $P_\Delta$ and the array $A$. For each
bit $A_i$, store just the seed $L_{i,A_i}$, where $L_{i,b}=G_{K_L}(i,b)$.
Combine the tokens for all trials in one dictionary
\[
  \mathcal D=\{G_{K_{\mathrm{tok}}}(r,Y,u): r\in[q],\ Y\in\{0,1\}^w,\ u\in U_Y\}.
\]
For each $q$-bit token $T$, define two seeds and their corresponding pads
\[
  d_T^-=\mathsf{Tree}_{K_-}(T),\qquad d_T^+=G_{K_+}(T),\qquad
  p_r^\pm(T)=G_{d_T^\pm}(\gamma,r).
\]
The minus pad masks a $w$-bit shift. The plus pads together mask the
$n$-bit index. The server receives a way to compute exactly one kind of
pad for each token.
\begin{itemize}[itemsep=1pt,topsep=3pt]
  \item For $T\in\mathcal D$, store $d_T^+$ with the dictionary entry.
  \item For $T\notin\mathcal D$, use a binary GGM tree~\cite{GGM86} rooted at
  $K_-$. Each bit of $T$ selects one of the two child seeds obtained by
  expanding the parent with a length-doubling pseudorandom generator.
  Store the prefix and root seed of each maximal subtree disjoint from
  $\mathcal D$. From the covering prefix the server derives $d_T^-$.
\end{itemize}

\head{Round 1.}
The client samples one uniform $\gamma$ for all trials. In each trial $r$,
it independently samples a uniform $Y_r$ and a fair bit $a_r$, then sets
$\Delta_r=\Phi_x^{-1}(Y_r)$. It sends $\gamma$ and a fresh garbling of a
circuit whose only clear outputs are
\begin{equation}\label{eq:token-outputs}
\begin{aligned}
 T_r&=G_{K_{\mathrm{tok}}}\bigl(r,Y_r,B_\gamma(Y_r)+a_r\gamma\bigr),&
 C_r&=\Delta_r+p_r^-(T_r) \quad (r\in[q]),\\
 E&=x+\sum_{r=1}^q p_r^+(T_r).
\end{aligned}
\end{equation}
The client includes the output decoding information and the selected
input labels for $x,K_{\mathrm{tok}},K_-,K_+$ and all $Y_r,a_r,\Delta_r$.
The wiring is public. All trials share the same sketch inputs $A[I_\gamma]$.

The client does not know these bits. For input wire $j$ reading
$i=I_\gamma[j]$, it sends both garbled labels under separate masks,
\[
  \mathsf{lab}_{j,b}+G_{L_{i,b}}(\gamma,j),\qquad b\in\{0,1\}.
\]
The client can compute both masks from $K_L$. The server reads $A_i$
and $L_{i,A_i}$ and recovers the label for the true bit.

\head{Round 2.}
The server evaluates the circuit. For every $r$ with $T_r\notin\mathcal D$,
it can unmask $\Delta_r$ from $C_r$. It uses only the first such $r$,
returning $r$ and the coefficient list of $P_{\Delta_r}$.
The client outputs $1-a_r+P_{\Delta_r}(v_r)$, where $v_r=(Y_r)_{1:n}$.
If every token hits, the server removes every pad from $E$ and returns
$g(x)$ with a distinct flag. Both replies are padded to the same length.

\head{Perfect correctness.}
We use the perfectly correct projective scheme $\mathsf{Garble1}$ of
Bellare, Hoang and Rogaway~\cite{BHR12}. If $a_r=F(Y_r)$,
then $T_r\in\mathcal D$ for every choice of keys and coins. Thus a miss
guarantees $1-a_r=F(Y_r)$ and~\eqref{eq:short-residual} gives the correct
answer. If all tokens hit, every plus pad is available, even if some tokens
coincide. The server then recovers $x$ exactly.

\head{Why the server is active.}
After reading $A[I_\gamma]$ and the associated seeds, the server computes
the tokens, looks up the corresponding keys and only then learns which
list to read. The client sends no further message. To garble the token
PRF, the GGM tree and the pad PRFs in~\eqref{eq:token-outputs}, the client
needs a circuit for the underlying one-way function. This is the
non-black-box step.

\newpage
\subsubsection{Privacy over polynomially many queries}\label{sec:active-privacy}

We show that the server's view can be simulated without the requested
indices. We can even give the server the association between each registered
token and its inputs. Fix a polynomial bound $Q$ on the number of queries.

\head{Simulating the garbling.}
First replace $G_{K_L}$ by a random function. For each $i$, the server has
one seed $L_{i,A_i}$. The other seed is independent and hidden. Replace the
pad functions under these hidden seeds by independent random functions,
one position at a time. Except with probability $\binom Q2 2^{-\nu}$, all
challenges are distinct. The wire number $j$ distinguishes repeated reads
within a query, so every label for the wrong bit is masked by a fresh
uniform string.

Only one label per input wire remains. We instantiate $\mathsf{Garble1}$
with a PRF-based dual-key cipher~\cite[Theorems~10 and~11]{BHR12}.
For an input fixed before garbling, the public wiring and outputs suffice
to simulate the garbled circuit, the selected labels and the decoding
data~\cite[Propositions~1 and~2]{BHR12}. Here $\Prep$ and $\gamma$ fix
the sketch inputs. The simulator masks their selected labels again using
the stored seeds. We simulate each fresh garbling before replacing any
PRF inside the circuit. This leaves only~\eqref{eq:token-outputs} to analyze.

\head{Which pads remain hidden?}
Only now do we replace $G_{K_{\mathrm{tok}}}$ by a single random function used
in preprocessing and in all queries. The dictionary is independent of
$K_-$ and $K_+$. In the minus tree expand only strict prefixes of dictionary
entries. The terminal seeds consist of the disclosed subtree roots and the
hidden leaves in $\mathcal D$. Replacing each expansion by two uniform
strings, parents before children, makes all terminal seeds independent
and uniform. The seed at each step is hidden and used only for that
expansion. Thus we can replace just the leaves in $\mathcal D$ by uniform
seeds while keeping the real disclosed roots. Both joint distributions
are indistinguishable from uniform.

Similarly, replace $G_{K_+}$ by a random function. The hidden minus seeds
on hits and the hidden plus seeds on misses can now be treated as independent
uniform keys. Replacing their pad functions by random functions makes
each hidden pad fresh, since $(\gamma,r)$ identifies a trial. The server
can still reproduce all pads for which it has seeds. These hybrids involve
only polynomially many keys. In particular, we can sample the challenges,
points and guesses in advance. They determine every token that will occur
in the $Q$ queries independently of the indices and of both pad keys.

\head{Why a wrong guess gives a fresh token.}
Write $U=\max_Y |U_Y|$. For each $Y$, we want the sets $U_Y$ and
$U_Y+\gamma_i$ for $i\in[Q]$ to be pairwise disjoint. A collision fixes
a challenge or the difference of two challenges to the sum of two elements
of $U_Y$. By a union bound, the probability of any intersection is at most
\[
  M U^2\left(Q+\binom Q2\right)2^{-\nu}.
\]
This is negligible since $MU^2=2^{O_\delta(w)}$ and
$\nu=\Theta_\delta(w\log w)$. The bound covers all of $U_Y$, even though
$H_\gamma(Y)$ depends on $\gamma$. When the lists are disjoint, each
wrong guess uses a fresh unregistered input, with $r$ separating trials
within a query. Its token is uniform. Since $|\mathcal D|\le qMU$, the
probability of any accidental hit is at most $Qq^2MU\,2^{-q}$.

\head{Simulating the outputs.}
In the final hybrid, draw the indicators of $a_r=F(Y_r)$ as independent
fair bits. They are independent of the points and, outside the events
above, give the hit pattern. For a hit, draw a uniform $Y_r$, use the
registered token for $u=W(Y_r,H_\gamma(Y_r))$ and draw $C_r$ uniformly.
For a miss, the fresh token is uniform outside $\mathcal D$ and independent
of $Y_r$. Given all tokens and the hit pattern, the points at the misses
remain independent and uniform. Since $\Phi_x$ is a permutation for every
$x$, the simulator can sample \emph{all} their shifts independently and
uniformly and form each $C_r$ with the available minus pad. One miss makes
$E$ uniform. The probability that all guesses are correct in some query is
at most $Q2^{-q}$. Outside these negligible events the simulator needs no
index, even across repeated queries.

\newpage
\subsubsection{One short coefficient list per shift}\label{sec:short-residual}

In Section~\ref{sec:degree} we lower the degree once and query the residual
recursively. For~\eqref{eq:short-residual} we perform all cancellations in
preprocessing. Each step adds a component to $Y$ so that a single bit
$F(Y)$ accounts for every canceled term.

\head{A useful form of cancellation.}
For a message $u$ of at most $cm$ bits, use a length-$m$ code of relative
distance at least $1-\eta$ over a constant alphabet, for fixed $c>0$ and
$0<\eta<1$. Write $c_i(u)$ for the indicator vector of the $i$th code symbol
with the zero coordinate omitted.
On a set $S$ of positions choose a radius $r$ with $2r<|S|-\eta m$.
Decode to the unit vector $e_u$ within radius $r$ of the restricted
codeword for $u$, and to zero outside all such balls. Extend this decoder
multilinearly using the weights in~\eqref{eq:sum}, and denote it by $D_S$.
For any fixed offsets $\beta_i$,
\begin{equation}\label{eq:vector-cancel}
 D_S\big((v_i,v_i c_i(u)+\beta_i)_{i\in S}\big)
    =v_S e_u+E,\qquad \deg_v E\le |S|-r-1.
\end{equation}
Indeed, every nonempty set of at most $r$ perturbations contributes zero
by the same decoding-ball argument. Taking the inner product with the
table of any function $f$ cancels $v_S f(u)$ up to lower-degree terms.

For efficient public encoding, set $a=\lceil 2\log_2 m\rceil$ and
$b=\lceil\eta a/(16(c+1))\rceil$. Use a Reed--Solomon code over
$\mathbb F_{2^a}$ with $\lfloor m/b\rfloor$ positions and dimension
$\lceil cm/a\rceil$. Its rate is at most $\eta/4$ for large $m$.
Encode each symbol by a length-$b$ inner code of relative distance
at least $1-\eta/4$. Over a sufficiently large constant alphabet, the
ball count in Section~\ref{sec:degree} guarantees that greedy selection
yields $2^a$ words. The search takes polynomial time since $b=O(\log m)$.
After padding, the distance is at least $(1-\eta)m$.

\head{Absorbing all high-degree terms into one bit.}
Choose $0<\xi<1/8$ with $H_2(\xi)<\zeta$, where $H_2$ denotes binary
entropy. Set $L_0=\lceil8/\xi\rceil+1$. For a shift
$\Delta=(s,\beta^1,\ldots,\beta^{L_0})$ set $v=x+s$ and define
\[
  u_a=(s,\beta^1,\ldots,\beta^{a-1}),\qquad
  h_i^a=v_i c_i^a(u_a)+\beta_i^a,\qquad
  \Phi_x(\Delta)=(v,h^1,\ldots,h^{L_0}).
\]
At step $a$ use the code above with $m=n$ and $\eta=\xi/4$.
Each $\beta_i^a$ has the width of one embedded symbol. The widths remain
constant in $n$ since $L_0$ is fixed. Given $x,Y$, recover $s=x+v$ and
then each $\beta^a$ in order. This proves the permutation and length bounds.

Initialize $F=0$ and the residual to $g(v+s)$. At step $a$, each term of
the residual has the form $v_S f_S(u_a)$. For every $|S|>\xi n$, add
\[
  \left\langle D_S^a\big((v_i,h_i^a)_{i\in S}\big),f_S\right\rangle
\]
to $F(Y)$ and, after substituting for $h^a$, to the residual.
With $r=\lfloor\xi n/4\rfloor$,~\eqref{eq:vector-cancel} lowers the degree
of each such term by more than $\xi n/4$. The new coefficients depend
only on $u_{a+1}$. The final residual $P_\Delta(v)$ has degree at most
$\xi n$, hence at most $2^{H_2(\xi)n}=O_\zeta(N^\zeta)$ coefficients.
All tables and coefficients can be computed by exhaustive evaluation
and Boolean interpolation on $O_\zeta(n)$ bits.

\subsubsection{A sketch with public read locations}\label{sec:public-sketch}

For~\eqref{eq:public-sketch}, choose $0<\rho<1/8$ with $H_2(2\rho)<\delta/4$.
Identify $Y$ with its zero padding to length $m=w+O(\sqrt w)$ and let
$F$ ignore the padding. We construct a public map $H_\gamma$ and a table
$W$ independent of $\gamma$ such that each coordinate of
$B_\gamma(z)=\gamma F(z)+W(z,H_\gamma(z))$ has degree at most $2\rho m$ in $z$.

\head{From low degree to public reads.}
Store $F,W$ in $A$. For every $z$ of weight at most $2\rho m$, read
$F(z)$ and $W(z,H_\gamma(z))$. The addresses depend only on $\gamma$.
The coefficient on $S$ is $\sum_{T\subseteq S}B_\gamma(1_T)$.
Starting with these values of $B_\gamma$, for each $i$ in turn add the
entry for $S\setminus\{i\}$ to that for $S$ whenever $i\in S$.
This computes all coefficients in $m$ passes over
at most $2^{H_2(2\rho)m}\le M^{\delta/2}$ entries. The circuit evaluates
the monomials at the private point with $\poly_\delta(m)$ gates per entry.

\newpage
\head{Fitting a long challenge into a short table index.}
Split $\gamma$ into $L=\Theta_\delta(\log w)$ blocks $\gamma_j$ of $m$ bits.
Giving each block its own $m$ code symbols would make $H_\gamma(z)$
too long to tabulate $W$. As in Section~\ref{sec:parallel}, the blocks
share cells. The new difficulty is that we must cancel high-degree terms
repeatedly. At each step we encode both the challenge block and the
interference from earlier steps.

Use a complete $P$-ary tree of depth $D$ with a dummy root and $T$
nonroot vertices. Each path describes successive cancellations. We
choose $P,D$ below as functions of $\rho$ alone.
Choose a constant integer $B$ with $T/B\le\rho$. Put
\[
 L=\left\lfloor\frac{\log_B w}{2T}\right\rfloor,\qquad
 g_0=B^{LT},\qquad m=g_0\lceil w/g_0\rceil.
\]
Thus $g_0\le\sqrt w$. Label positions by a copy number in $[m/g_0]$ and
a vector of $L$ base-$B$ digits for each nonroot vertex. At vertex $p$,
partition positions into equal blocks by fixing all digits in the subtree
rooted at $p$. Each block has size at least $\sqrt w$. Ancestor blocks
refine descendant blocks, and sibling partitions are independent under
a uniform position.

\head{Sharing a cell.}
For challenge block $j$, let $J_j$ consist of positions where digit $j$
is nonzero at every nonroot vertex. Its complement $I_j$ has size at most
$Tm/B\le\rho m$. At vertex $p$, route each $i\in J_j$ to the cell
$e_{p,j}(i)$ obtained by zeroing digit $j$ at $p$ and appending its
old value. This map is injective for fixed $p,j$. Each cell stores the
sum of all symbols routed to it, each multiplied by the corresponding
$z_i$. There are $T(B-1)m$ cells of constant width. Their concatenation
is $H_\gamma(z)$.

\head{What a cell contains.}
Each symbol has two components. The global one is symbol $i$ of a
length-$m$ encoding of $\gamma_j$. For a block $b$ at $p$ let $u_{j,b}$
collect the interference at the strict nonroot ancestors of $p$ on
$b\cap J_j$, padding the other positions with zeros. The local component
is the symbol at $i$ of a length-$|b|$ encoding of $u_{j,b}$. At $p$, all $j$
use the same global and local codes from Section~\ref{sec:short-residual}
with $\eta=\rho/32$. Writing $t_{p,j,i}$ for the two indicator
vectors with their zero coordinates omitted, define the interference
$\beta_{p,j,i}$ by
\begin{equation}\label{eq:interference}
 H_\gamma(z)_{p,e_{p,j}(i)}=z_i t_{p,j,i}+\beta_{p,j,i}.
\end{equation}
This determines all cells from the root down. At the first level the
local message is empty. At later levels it has $O_\delta(|b|)$ bits by
induction, so all symbol widths are constant and the computation takes
$\poly_\delta(m)$ time.

\head{Which variables enter the interference?}
Fix $\gamma$ and $j$. Every $\beta_{p,j,i}$ depends only on $z|_{I_j}$.
Indeed, a different sender to $e_{p,j}(i)$ zeroes a digit other than $j$.
Its position therefore already has digit $j$ equal to zero at $p$.
This digit is fixed throughout the sender's block at $p$. Tracing its
local message backwards preserves this zero. Earlier collisions change
only an ancestor's digits, and each earlier encoding uses a block
contained in the block at $p$. Thus every position reached lies in $I_j$.

For example, consider digits $1$ and $2$ at $p$, holding all other digits
fixed. For $c\ne0$, a sender for $j=1$ at $(c,0)$ and one for $j=2$ at
$(0,c)$ both map to the cell $((0,0),c)$. The second sender's entire
block has first digit zero, so it lies in $I_1$.

\head{Reconstructing a block from a guess.}
Given $z,h$ and a guess $g'$ for $\gamma_j$, traverse the strict nonroot
ancestors $a$ of $p$ in order. At $i\in b\cap J_j$, recompute the symbol
$\widehat t_{a,j,i}$ from $g'$ and the interference already reconstructed.
Set
\[
  \widehat\beta_{a,j,i}=h_{a,e_{a,j}(i)}+z_i\widehat t_{a,j,i}.
\]
Collect these values into $\widehat u_b(g')$. For $h=H_\gamma(z)$ and
$g'=\gamma_j$, induction using~\eqref{eq:interference} gives
$\widehat u_b(g')=u_{j,b}$. Even for a wrong guess, once the true
interference is fixed, only variables from $b\cap J_j$ enter this
reconstruction. Every ancestor block used to recompute a symbol lies
inside $b$.

\newpage
\head{The induction invariant.}
Fix $j$ and an assignment to $z|_{I_j}$. We construct the corresponding
entries of the $j$th block $W_j(z,h)$ of $W$, initially zero. Let
$\mathcal P$ consist of the nonroot vertices on the current path.
Treat $\gamma_j$ and $\beta_{\mathcal P}=(\beta_{a,j,i})_{a\in\mathcal P,\,i\in J_j}$
as independent formal parameters. Until the last step, we measure degree
only in the variables $z_i$ for $i\in J_j$, using multilinear representatives
over $\F$. Each residual term has the form
\begin{equation}\label{eq:sketch-term}
   z_S f(\gamma_j,\beta_{\mathcal P}),\qquad S\subseteq J_j,\qquad z_S=\prod_{i\in S}z_i,
\end{equation}
where $f$ is a table of $m$-bit vectors defined for all parameter values.
Initially we expand $\gamma_j F(z)$ at the root, where $\mathcal P$ is empty.
At every stage, substituting the actual interference into the sum of
the residual terms gives
\[
   \gamma_j F(z)+W_j(z,H_\gamma(z)).
\]
Keep terms with $|S|\le\rho m$ in the sum unchanged. For each larger
support we choose a child using $S$ alone. The correction at that child
will lower the degree by at least $\rho\tau m/32$, where $\tau=\rho/256$.

\head{Choosing a partition.}
Set $P=\lceil4/(\tau\rho^2)\rceil$. Call a block $b$ bad if
$|S\cap b|<\rho|b|/2$ and good otherwise. Choose the first child with
at most a $\tau$ fraction of bad blocks. To see that one exists, let
$X$ indicate membership in $S$ at a uniform position and let $X_p$ be
its conditional mean given the block at child $p$. The centered $X_p$
are pairwise orthogonal by sibling independence. Since
$\operatorname{Cov}(X,X_p)=\operatorname{Var}(X_p)$, we get
$\sum_p\operatorname{Var}(X_p)\le\operatorname{Var}(X)\le1$.
Some child has variance at most $1/P$. As $\mathbb E X>\rho$, Chebyshev's
inequality bounds its fraction of bad blocks by $4/(P\rho^2)\le\tau$.

\head{Global and local decoding.}
Let the chosen child $p$ have $K$ blocks of size $s=m/K$.
Grouping $\beta_{\mathcal P}$ by these blocks gives precisely the
messages $(u_{j,b})_b$, up to zero padding, which $f$ ignores.
For each good block split $S\cap b$ as evenly as possible, putting
one half in a common set $S_0$ and denoting the other by $S_b$.
For bad blocks put $S_b=S\cap b$. These sets partition $S$.
Since $s\ge\sqrt w$, for large $m$ each good block contributes at
least $\rho s/5$ positions to each half. Thus
$|S_0|\ge(1-\tau)K\rho s/5\ge\rho m/6$.

Apply~\eqref{eq:vector-cancel} on $S_0$ to the global components and
on each good $S_b$ to the local ones, using the corresponding cells of
$h$ as second inputs. The radii $\lfloor\rho m/16\rfloor$ and
$\lfloor\rho s/16\rfloor$ are valid since $\eta=\rho/32$.
For the degree analysis, adjoin the interference at $p$ to the
formal parameters. At each $a\in\mathcal P\cup\{p\}$ substitute
$h_{a,e_{a,j}(i)}=z_i t_{a,j,i}+\beta_{a,j,i}$ for $i\in J_j$.
These are the only cells used for $j$ along this path. Injectivity
for fixed $a,j$ makes the substitution consistent. For every parameter
assignment the decoder outputs satisfy
\[
 \begin{aligned}
 V_0&=z_{S_0} e_{\gamma_j}+E_0,&\qquad \deg E_0&<|S_0|-\rho m/16,\\
 V_b&=z_{S_b} e_{u_{j,b}}+E_b,& \deg E_b&<|S_b|-\rho s/16.
 \end{aligned}
\]
At each ancestor, $\widehat\beta_{a,j,i}=\beta_{a,j,i}+z_i(t_{a,j,i}+\widehat t_{a,j,i})$.
Thus even for formal assignments that no challenge realizes, the true
guess recovers $u_{j,b}$ exactly and a wrong guess uses variables only
from $b\cap J_j$.

\head{Truncating the expansion.}
A single local error may lower the degree by only $O(s)$.
We arrange that every surviving term contains either a global error
or many local errors. For each guess $g'$ put
$L_b(g')=z_{S_b}e_{\widehat u_b(g')}$ in every block. Extend $f$
multilinearly in the unit vectors for the block messages by setting
\[
  \overline f_{g'}((X_b)_b)=\sum_{(u_b)_b} f(g',(u_b)_b)\prod_b X_b[u_b].
\]
In $\overline f_{g'}((L_b(g'))_b)$ write
$L_b(g')=V_b+\bigl(L_b(g')+V_b\bigr)$ for each good block.
Call a block selected if we take the parenthesized summand.
Let $C_{g'}$ be the sum of terms with at most $\lfloor\tau K\rfloor$
selected blocks. Bad blocks always retain $L_b(g')$.

\newpage
\head{Adding the correction.}
Add $\sum_{g'\in\F^m} V_0[g']C_{g'}$ to $W_j(z,h)$. This uses only
$z,h$ and the table of $f$. In particular, $\Prep$ sums over guesses
without knowing $\gamma_j$. Add the same expression to
\eqref{eq:sketch-term} after the formal substitutions along the path.
This preserves the invariant by~\eqref{eq:interference}.

For the true guess, reconstruction gives $L_b(\gamma_j)=z_{S_b}e_{u_{j,b}}$
for every assignment of the formal interference. Since the sets
$S_0,(S_b)_b$ partition $S$, the original term is exactly
$z_{S_0}\overline f_{\gamma_j}((L_b(\gamma_j))_b)$. Substituting for
$V_0$ therefore leaves
\[
  z_{S_0}\Bigl(\overline f_{\gamma_j}((L_b(\gamma_j))_b)+C_{\gamma_j}\Bigr)
  +\sum_{g'\in\F^m} E_0[g']C_{g'}.
\]

\head{Omitted terms for the true guess.}
The first summand contains precisely the terms omitted by truncation.
Each selected factor is $L_b(\gamma_j)+V_b=E_b$ and loses more than
$\rho s/16$ degrees relative to $|S_b|$. All other factors have degree
at most their respective support sizes. Since each omitted term has
more than $\tau K$ selected blocks, the total drop exceeds
$\tau K\rho s/16=\tau\rho m/16$.

\head{Global decoding errors.}
In the second summand the guess $g'$ may be wrong. An unselected good
block contributes $V_b$, which uses only variables in $S_b$ after
formal substitution. Only bad and selected blocks use the reconstructed
message $\widehat u_b(g')$. Even there, the reconstruction uses variables
only in $b\cap J_j$. In each term of $C_{g'}$, at most
$\tau K+\lfloor\tau K\rfloor$ blocks can therefore introduce variables
outside their assigned supports. Charging all
$s$ positions in each such block gives
\[
  \deg C_{g'}\le\sum_b |S_b|+2\tau Ks=|S|-|S_0|+2\tau m.
\]
Hence $\deg(E_0[g']C_{g'})<|S|-\rho m/16+2\tau m$. Both degree drops
exceed $\rho\tau m/32$.

\head{Iteration and preprocessing.}
Expanding in the variables on $J_j$ gives terms of
the form~\eqref{eq:sketch-term} with path $\mathcal P\cup\{p\}$.
After $D=\lceil32/(\rho\tau)\rceil+1$ levels, every support has size
at most $\rho m$. Now fix the full challenge and substitute the actual
interference. As the initial assignment to $z|_{I_j}$ varies,
each coefficient is a function of these bits alone. Its multilinear
degree is at most $|I_j|\le\rho m$, giving total degree at most $2\rho m$.

For each $j$ and path, $z,h,\gamma_j$ and the formal interference
together have $O_\delta(m)$ bits. Enumerating all assignments, supports,
guesses, subsets of blocks and decoder inputs takes $2^{O_\delta(m)}$
time. The number of paths depends only on $\delta$. Processing the $L$
blocks separately avoids enumerating full challenges.

\subsubsection{Efficiency}\label{sec:active-efficiency}

There are at most $qMU$ registered tokens. Each lies on a path of length
$q$, so the pruned tree has at most $q|\mathcal D|$ internal vertices
and at most $1+q|\mathcal D|$ disclosed prefixes.
Sort the dictionary by token and the disjoint prefix intervals by left
endpoint. Binary search locates a hit or the prefix covering a miss.
At most $q$ generator evaluations then recover $d_T^-$. The shift directly
addresses a fixed-length list. Preprocessing and storage are $N^{O_\eps(1)}$.

Choose $0<\zeta<\eps/4$. Since $w\le C_\zeta n$, we have
$M\le(2N)^{C_\zeta}$. Take $0<\delta<\eps/(4C_\zeta)$.
The sketch circuit has
$M^\delta\poly_\delta(w)$ gates per trial. All cryptographic operations
on short inputs have circuits of size $\poly(n+\kappa)$. Garbling costs
a polynomial in $n+\kappa$ per gate~\cite{BHR12}. Counting all $q$ trials,
circuit generation, both possible replies and client decoding, the
communication, locality and both online running times are at most
\[
  O_\eps\big((1+N^\zeta+M^\delta)(n+\kappa)^a\big)
\]
for a fixed $a\ge1$. Choose $0<\alpha<\eps/(4a)$ and
$\kappa=\min\{\lfloor\lambda/4\rfloor,\lfloor N^\alpha\rfloor\}$.
The bound is $O_\eps(N^\eps)$, and $\kappa=\lambda^{\Theta(1)}$
preserves security as in Section~\ref{sec:security}. Generating the
$\lambda$-bit key costs $O(\lambda)$ and only its first $4\kappa$ bits
are read online. Below the fixed thresholds, use a full download.

\newpage
\subsection{Why interactive SK-DEPIR implies one-way functions}\label{sec:converse}

Fix an efficiently computable database length $N=\lambda^{\Theta(1)}$.
Consider any SK-DEPIR scheme in the sense of~\cite[Definition~2.1]{LMW25},
allowing polynomially many rounds of interaction and arbitrary polynomial-time
server computation. To prove Theorem~\ref{thm:converse}, we extend the
nonadaptive argument of Boyle, Ishai, Pass and Wootters~\cite[Proposition~3.4]{BIPW17}.

Given the key, we can use a transcript augmented with the server's coins
and reads to predict the requested bit. Sublinear locality makes the same
information of little help at an independent random index. We use this
gap to separate two distributions statistically. By considering many
queries with the same key, we show that the separation persists when we
hide the key. Privacy then gives computational indistinguishability.

Choose $\DB$ uniformly and $i,j$ independently and uniformly
in $\idx M$, where $M=2^{\lfloor\log_2N\rfloor}$ allows exact sampling.
Run $\Pi$ at $i$. Let $\tau$ contain the messages, server coins and locations
accessed with their contents, excluding the rest of $\pDB$.

\head{With the key.}
Given the key, the index and both random tapes, all independent of $\DB$,
one can replay $\Pi$ from $\pN$ and one bit for each new location read.
Thus $\MI(\DB;k,\tau)\le\ell(\lambda,N)+O(\log\lambda)=o(M)$. Yet given
$(k,\tau,i)$ we can predict $\DB[i]$ almost perfectly by resampling the
client's coins conditional on the transcript. For fixed $k,i,\tau$,
consistency places separate conditions on the client coins and on the
server's data and coins. This preserves correctness.

Independence gives
$\sum_{a\in\idx M}\MI(\DB[a];k,\tau)\le\MI(\DB;k,\tau)$.
By Pinsker's inequality and averaging, prediction of $\DB[j]$ given
$(k,\tau,j)$ succeeds with probability at most $1/2+o(1)$. Scoring with
$\DB$ gives statistical distance at least $1/2-o(1)$ between
$(\DB,k,\tau,i)$ and $(\DB,k,\tau,j)$.

\head{Removing the key.}
Run $\Pi$ at $Q$ independent uniform indices $i_a\in\idx M$ with the same
$k$ and $\pDB$. Draw $U$ uniformly from $[Q]$ and let
$V=(\DB,\pDB,U,(i_a,\tau_a)_{a<U},\tau_U)$. Pad $k$ to a fixed polynomial
length. By the chain rule,
\[
  \MI(k;i_U\mid V)
  \le \frac{1}{Q}\MI\big(k;(i_a,\tau_a)_{a=1}^Q\mid\DB,\pDB\big)
  \le \frac{|k|}{Q}.
\]
Compare $(V,i_U)$ and $(V,j)$. Appending a key drawn from the conditional
distribution of $k$ given $V$ alone preserves their statistical distance.
We use this sampling step only in the statistical analysis, so it need not
be efficient. For $j$, this gives the true joint law with the key. For $i_U$,
Pinsker's inequality bounds the statistical distance from the true joint law
by $O(\sqrt{|k|/Q})$. Projecting the true keyed laws onto one execution
gives the gap above. Take $Q$ to be the next power of two above $128(|k|+1)$. The distance
remains constant.

Both distributions are efficiently samplable. Take two independent uniform
indices $a,a'\in\idx M$ and display $a$ alongside $V$. A challenge at $a$
gives the first distribution and one at $a'$ gives the second. By averaging,
a nonuniform adversary can hardwire $\DB,U$, the earlier indices and the pair
$(a,a')$ to preserve any distinguishing gap. Thus SK-DEPIR security gives
computational indistinguishability. The existence of efficiently samplable
distributions that are computationally indistinguishable and have constant
statistical distance implies the existence of one-way functions~\cite{Gol90}.
Naor and Rothblum~\cite[Theorem~4.1]{NR06} prove a more general statement
using the equivalence of distributional one-way functions and one-way
functions due to Impagliazzo and Luby~\cite{IL89}.

\newpage
\section{Related work}\label{sec:related}

\head{Secret-key preprocessing.}
Boyle, Ishai, Pass and Wootters~\cite{BIPW17} and Canetti, Holmgren and
Richelson~\cite{CHR17} studied PIR with secret-key preprocessing.
Canetti et al.\ obtain SK-DEPIR from OWFs with storage that grows with
the query bound fixed at setup. Each of our protocols reuses one encoding
for any polynomial number of queries.

The reusable candidates of~\cite{BIPW17,CHR17} led to the study of permuted
puzzles~\cite{BHW19,BHMW21}. Chen et al.~\cite{CIJ26} use permuted codes to
obtain candidate SK-DEPIR schemes with constant storage overhead. We rely
only on OWFs at the cost of $N^{O_\eps(1)}$ storage.

\head{Two-round SK-PIR from one-way functions.}
Bitansky and Mazor~\cite[Sections~1.1 and~4]{BM26} obtain
$\sqrt N\,\lambda\,\polylog(N)$ communication and $N\poly(\lambda,\log N)$
server time. They ask whether OWFs alone suffice to improve the square-root
dependence on $N$. Theorem~\ref{thm:two-round} answers this question while
preserving two rounds. For $N=\lambda^{\Theta(1)}$ and every fixed
$0<\eps<1$, it achieves perfect correctness and $O_\eps(N^\eps)$
communication, locality and online time for both parties.

Bitansky and Mazor arrange the database as a matrix. The server evaluates
a garbled circuit on every row and returns one bit per row. We use their
technique to give the server input labels for just the bits of a short
sketch. A single evaluation then tells the server which coefficient
list to return or, in the fallback case, which bit to read.

\head{Communication and interaction.}
Chen et al.~\cite{CIMR26} achieve $O(N^\eps)$ communication under the
learning parity with noise (LPN) assumption. Bitansky, Couteau and
Mazor~\cite{BCM26} obtain $\poly(\lambda,\log N)$ communication in
$O(\log N)$ rounds in the random oracle model or under max-noise LPN.
Both our protocols adapt their guessing strategy~\cite[Section~1.2]{BCM26}.
In Section~\ref{sec:passive} the client reveals the shift after reading a zero.
In Section~\ref{sec:active} a dictionary miss lets the server recover it directly.

\head{Black-box lower bounds.}
Lin, Mook and Wichs~\cite[Corollary~5.2]{LMW25} rule out fully black-box
constructions (in the sense of~\cite{RTV04}) of two-round passive-server
SK-DEPIR from OWFs.
Theorem~\ref{thm:main} keeps the server passive and uses additional rounds.
In Theorem~\ref{thm:two-round}, the server is active and the client makes
non-black-box use of the OWF when garbling the circuit. Our results leave
open whether a fully black-box construction with an active server can
achieve two rounds.

The lower bound of Hoover, Persiano and Yeo~\cite[Theorem~1.2]{HPY26} for
public-key DEPIR allows arbitrary interaction but assumes an oracle-independent
encoding. We use a secret PRF key to build the verification arrays in
Section~\ref{sec:passive} and the token dictionary in Section~\ref{sec:active}.

\head{Unkeyed PIR.}
In classical PIR~\cite{CGKS95,KO97,KO00}, the client holds no secret key for
the database. Beimel, Ishai and Malkin~\cite{BIM00} introduced preprocessing
to reduce server work. Lin, Mook and Wichs~\cite{LMW23} obtain unkeyed DEPIR
from Ring LWE. Lee~\cite{Lee25,Lee26} gives constructions in the common
reference string model from LWE and quadratic residuosity.
Xiao et al.~\cite{XZO26} study concrete storage and query costs.

\head{Public and private hints.}
Persiano and Yeo~\cite{PY22} relate the size of a public hint to server
time. Yeo~\cite{Yeo22} studies private client hints for unencoded databases.
Clients can fetch a hint before choosing the index~\cite{CK20} and amortize
its cost over several queries~\cite{CGHK22}. Dujmovic, Lai and
Wichs~\cite{DLW26} achieve perfect privacy by updating the hint after each
retrieval. In both our protocols, the client keeps only a fixed,
database-independent key.

\head{Multi-server PIR.}
Henzinger and Ragavan~\cite{HR26a,HR26b} obtain sublinear server work with
two servers and nearly linear storage. Jo~\cite{Jo26} achieves
$O_\eps(N^\eps)$ work and linear storage with a number of servers depending
on $\eps$. Liu~\cite{Liu26} obtains logarithmic query length, and
Ragavan~\cite{Rag26} and Zyskind~\cite{Zys26} obtain quasi-polylogarithmic
total communication. We adapt Ragavan's cancellation argument to reduce
the degree recursively in Section~\ref{sec:degree} and to obtain a short
coefficient list for each shift in Section~\ref{sec:short-residual}.

\clearpage
\pdfbookmark[1]{References}{refs}

\end{document}